\documentclass[12pt]{article}
\usepackage[letterpaper,textwidth=5.84in,textheight=8.12in,top=1.38in,headheight=16pt,headsep=22pt,footskip=32pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,xcolor}
\definecolor{ink}{HTML}{18314B}
\definecolor{accent}{HTML}{185478}
\usepackage[linkcolor=accent,citecolor=accent,urlcolor=accent,colorlinks=true]{hyperref}
\hypersetup{pdftitle={Distances of inverted pairs},pdfauthor={Jaden Wong},pdfsubject={Exact cost ranges at a fixed inversion count}}
\newtheorem{thm}{Theorem}[section]

\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}

\newcommand{\lead}[1]{\par\medskip\noindent\textcolor{accent}{\textbf{#1}}\enspace}

\newcommand{\floor}[1]{\left\lfloor#1\right\rfloor}

\renewcommand{\arraystretch}{1.1}
\selectfont
\begin{document}
\thispagestyle{plain}
\noindent{\color{accent}\small\scshape Permutation statistics}\par
\vspace{.8em}
\noindent{\color{ink}\huge\bfseries Distances of inverted pairs\par}
\vspace{.55em}
\noindent{\Large Exact cost ranges at a fixed inversion count\par}
\vspace{.9em}
\noindent Contributed by Jaden Wong \hfill {\small MSC 2020 \enspace 05A05}\par
\vspace{.6em}
{\color{accent}\hrule height 1pt}

\begin{abstract}
For a permutation with a prescribed number of inversions we study the attainable sums of the value differences across those inversions. The deficit below the triangular bound counts pairs of disjoint inversion edges plus twice the triangle count. This gives a forbidden band below the upper endpoint and characterizes equality. A subset recurrence computes both endpoints and the missing interior costs through length fifteen. At length fifteen the two statistics jointly attain 11718 distinct pairs.
\end{abstract}
\section{Two prices for a reversal}
A ranking of $1,\ldots,n$ is compared with the increasing order. When $x>y$ and $x$ appears first, charge one unit to $I$ and $x-y$ units to $D$. Thus $4123$ has $(I,D)=(3,6)$ whereas $3214$ has $(3,4)$. If one knows $I$, which values of $D$ are still possible? Even an exact interval of uncertainty loses information. At length nine and four inversions both 8 and 10 occur but 9 does not.

Sack and \'Ulfarsson \cite{sack} consider refined inversion statistics including sums of position differences over non-inversions. Inverting the permutation interchanges position and value roles, and taking complements of pair sets relates inversion and non-inversion sums. Here our object is the support at a specified ordinary inversion count. We retain all holes in this support in the calculation.

Write $p_j$ for the entry at position $j$. We have
\[
  D=\tfrac12\sum_j(p_j-j)^2 .
\]
Indeed exchanging an adjacent inverted pair $x,y$ removes $x-y$ from $D$. Expanding the squares shows that it removes $2(x-y)$ from the sum on the right before division. Iteration terminates at the identity because $I$ falls by one at every exchange. This also shows that $D$ is the total cost of sorting by adjacent inverted exchanges if exchanging two items costs their difference. The order of exchanges is irrelevant.

\section{An exact deficit}
Build a simple graph on the values with the inversions as edges. Let $P$ count unordered pairs of edges having no common vertex and $Q$ count triangles. Set $i=I$.
\begin{thm}
For every ranking,
\[
 \binom{i+1}{2}-D=P+2Q.
\]
\end{thm}
\begin{proof}
Each edge contributes one plus the number of intermediate values. The surplus $D-i$ thus counts triples $a<b<c$ in which $c$ precedes $a$. Such a triple has either two or three inversion edges. Conversely two edges force the outer edge, since otherwise the other two edges would put $c$ before $b$ before $a$. So the surplus counts each triple with at least two edges once.

An unordered pair of incident edges specifies exactly one triple. A triple with two edges contributes one incident pair, while a triangle contributes three. Thus $\binom i2-P=(D-i)+2Q$, proving the formula.
\end{proof}

Equality at the upper bound requires pairwise intersecting edges and no triangle. With at least two edges these must all share a vertex. Indeed a third edge missing the common vertex of the first two would have to complete a triangle. Conversely any such star gives equality. At the opposite endpoint $D=i$ requires that all inverted pairs be consecutive values, and two such edges cannot meet since that would force a third. The graph must be a matching of consecutive values. Both endpoint descriptions allow isolated vertices.

\begin{cor}
For $0\le i<n$ the upper endpoint is $\binom{i+1}2$, and for $0\le i\le\floor{n/2}$ the lower endpoint is $i$. For $2\le i<n$ precisely $2(n-i)$ rankings attain the upper endpoint.
\end{cor}
\begin{proof}
Moving the first item of a consecutive interval of size $i+1$ to its end realizes the upper value. Swapping $i$ disjoint adjacent pairs realizes the lower value in its stated range. For enumeration remove the star center. The remaining list must be increasing. Reinserting the center changes its rank by exactly $i$ positions because it crosses a consecutive segment in just one direction. There are $n-i$ moves each way, and at least two edges give a unique center.
\end{proof}

\section{A gap below the maximum}
\begin{prop}
If $i\ge4$ and the upper triangular bound is strict, the deficit is at least $i-2$.
\end{prop}
\begin{proof}
Given a triangle, every other edge misses at least one of its three edges. Thus $P+2Q\ge i-3+2$. Otherwise there must be two disjoint edges. Fix them. A remaining edge meeting both joins their endpoint sets. Such joining edges form a matching since two sharing an endpoint would give a triangle. If there are $t$ of them, they contribute $\binom t2$ disjoint pairs among themselves. Counting also the fixed pair and one disjoint pair for each remaining edge missing at least one fixed edge gives
\[
 P\ge 1+(i-2-t)+\binom t2\ge i-2
\]
for $t=0,1,2$.
\end{proof}
Consequently the integers strictly between $\binom{i+1}2-(i-2)$ and $\binom{i+1}2$ are impossible regardless of the supply of extra items. For $i=4$ the deficit two occurs for $3412$, whose four edges form a cycle. For general $i$ a star with $i-1$ edges followed by one separate inverted pair gives deficit $i-1$ on $i+2$ items. Thus the bound is within one of optimal whenever that much space is available. Appending larger values in order preserves both statistics.

Reversing the list sends $(I,D)$ to $(N-I,T-D)$, where $N=\binom n2$ and $T=\sum_{h=1}^{n-1}h(n-h)=\binom{n+1}3$. All these restrictions therefore give corresponding restrictions at the other end.

\section{Computing the full support}
For a subset $B$ of the values let $F(B,i)$ be the set of costs at inversion count $i$ in an ordering of $B$. Keep the original value labels when measuring differences. Initialize $F(\varnothing,0)=\{0\}$ and all infeasible states to the empty set. For $x\in B$ write
\[
 u_x=\#\{y\in B:y>x\},\qquad v_x=\sum_{y\in B,\ y>x}(y-x).
\]
Choosing $x$ last gives the recursion
\[
 F(B,i)=\bigcup_{x\in B}\big(v_x+F(B\setminus\{x\},i-u_x)\big).
\]
The only new inversions have second entry $x$. Every shorter ordering can be extended in this way, proving both inclusions. To recover a witness for an attained pair one may choose any term of the union containing its cost and trace backwards to the empty set.

The accompanying program stores a cost set as a binary integer with digit $d$ marking membership of $d$. Translation shifts digits and union takes their logical OR. This uses at most $2^n(N+1)(T+1)$ bits for digits alone and at most $n2^n(N+1)$ shifts and unions. The representation records existence only. Replacing union by addition of coefficient arrays would count rankings but would require carrying the full multiplicities separately.

\lead{Checks and reading guide.}
For each length two through eight a direct permutation loop computes the squared displacement independently and checks every digit. Reversal is checked through fifteen. In the tables $L,H$ denote the extreme costs. Holes count the missing integers inside $[L,H]$. The first and last holes need not delimit a single missing interval. For example at length nine and $i=10$ the interval from 16 to 36 contains just two holes. Reflected rows are omitted.

Lean 4.19.0 checked the squared exchange identity and inequalities for the three inversion indicators twice. The graph argument and table generation are outside Lean. Running \texttt{anc/check.py} with Python and assertions enabled regenerates the table source. OpenAI Codex generated the paper and code under the direction of contributor Jaden Wong. No human review is claimed.

\clearpage\subsection*{Rankings of length 9}
The other half follows by replacing $(i,d)$ with $(36-i,120-d)$. The final columns give the first and last missing interior costs.
\begin{center}\renewcommand{\arraystretch}{0.94}\small\setlength{\tabcolsep}{5pt}\begin{tabular}{rrrrrrr}\toprule
$i$&$L$&$H$&attained&holes&first&last\\\midrule
0&0&0&1&0&--&--\\
1&1&1&1&0&--&--\\
2&2&3&2&0&--&--\\
3&3&6&4&0&--&--\\
4&4&10&6&1&9&9\\
5&6&15&8&2&13&14\\
6&7&21&12&3&18&20\\
7&9&28&15&5&21&27\\
8&11&36&19&7&27&35\\
9&12&37&22&4&13&36\\
10&15&39&23&2&16&36\\
11&19&42&24&0&--&--\\
12&20&48&27&2&21&45\\
13&24&55&29&3&52&54\\
14&27&63&30&7&30&62\\
15&29&64&30&6&30&63\\
16&30&66&30&7&31&63\\
17&38&73&30&6&39&72\\
18&39&81&31&12&40&80\\
\bottomrule\end{tabular}\end{center}
\lead{Reading the support.} Among the displayed rows the largest number of holes is 12, first reached at $i=18$. There are 657 distinct pairs over the full range of inversion counts.
\clearpage\subsection*{Rankings of length 10}
The other half follows by replacing $(i,d)$ with $(45-i,165-d)$. The final columns give the first and last missing interior costs.
\begin{center}\renewcommand{\arraystretch}{0.94}\small\setlength{\tabcolsep}{5pt}\begin{tabular}{rrrrrrr}\toprule
$i$&$L$&$H$&attained&holes&first&last\\\midrule
0&0&0&1&0&--&--\\
1&1&1&1&0&--&--\\
2&2&3&2&0&--&--\\
3&3&6&4&0&--&--\\
4&4&10&6&1&9&9\\
5&5&15&9&2&13&14\\
6&7&21&12&3&18&20\\
7&9&28&15&5&21&27\\
8&10&36&20&7&27&35\\
9&12&45&25&9&34&44\\
10&15&46&28&4&42&45\\
11&17&48&30&2&44&46\\
12&18&51&33&1&19&19\\
13&21&56&35&1&22&22\\
14&25&63&37&2&59&61\\
15&29&71&39&4&67&70\\
16&30&80&42&9&31&79\\
17&34&81&44&4&77&80\\
18&37&83&47&0&--&--\\
19&39&88&48&2&40&41\\
20&40&96&48&9&41&95\\
21&45&105&50&11&46&104\\
22&54&106&49&4&55&105\\
\bottomrule\end{tabular}\end{center}
\lead{Reading the support.} Among the displayed rows the largest number of holes is 11, first reached at $i=21$. There are 1250 distinct pairs over the full range of inversion counts.
\clearpage\subsection*{Rankings of length 11}
The other half follows by replacing $(i,d)$ with $(55-i,220-d)$. The final columns give the first and last missing interior costs.
\begin{center}\renewcommand{\arraystretch}{0.94}\small\setlength{\tabcolsep}{5pt}\begin{tabular}{rrrrrrr}\toprule
$i$&$L$&$H$&attained&holes&first&last\\\midrule
0&0&0&1&0&--&--\\
1&1&1&1&0&--&--\\
2&2&3&2&0&--&--\\
3&3&6&4&0&--&--\\
4&4&10&6&1&9&9\\
5&5&15&9&2&13&14\\
6&7&21&12&3&18&20\\
7&8&28&16&5&21&27\\
8&10&36&20&7&27&35\\
9&12&45&25&9&34&44\\
10&13&55&31&12&14&54\\
11&16&56&35&6&46&55\\
12&18&58&38&3&53&56\\
13&21&61&40&1&57&57\\
14&23&65&41&2&24&64\\
15&24&72&45&4&25&69\\
16&28&80&49&4&29&78\\
17&31&89&52&7&32&88\\
18&36&99&54&10&86&98\\
19&39&100&56&6&90&99\\
20&40&102&58&5&41&100\\
21&45&105&59&2&46&101\\
22&49&113&61&4&53&111\\
23&52&122&62&9&54&121\\
24&54&132&63&16&55&131\\
25&55&133&63&16&56&132\\
26&65&135&62&9&66&133\\
27&66&144&63&16&67&143\\
\bottomrule\end{tabular}\end{center}
\lead{Reading the support.} Among the displayed rows the largest number of holes is 16, first reached at $i=24$. There are 2056 distinct pairs over the full range of inversion counts.
\clearpage\subsection*{Rankings of length 12 (lower range)}
The other half follows by replacing $(i,d)$ with $(66-i,286-d)$. The final columns give the first and last missing interior costs.
\begin{center}\renewcommand{\arraystretch}{0.94}\small\setlength{\tabcolsep}{5pt}\begin{tabular}{rrrrrrr}\toprule
$i$&$L$&$H$&attained&holes&first&last\\\midrule
0&0&0&1&0&--&--\\
1&1&1&1&0&--&--\\
2&2&3&2&0&--&--\\
3&3&6&4&0&--&--\\
4&4&10&6&1&9&9\\
5&5&15&9&2&13&14\\
6&6&21&13&3&18&20\\
7&8&28&16&5&21&27\\
8&10&36&20&7&27&35\\
9&11&45&26&9&34&44\\
10&13&55&32&11&42&54\\
11&15&66&38&14&46&65\\
12&16&67&43&9&17&66\\
13&19&69&46&5&20&67\\
14&22&72&49&2&67&68\\
15&24&76&53&0&--&--\\
16&27&82&56&0&--&--\\
\bottomrule\end{tabular}\end{center}
The cost spread at the end of this range is $55$.
\clearpage\subsection*{Rankings of length 12 (upper range)}
The other half follows by replacing $(i,d)$ with $(66-i,286-d)$. The final columns give the first and last missing interior costs.
\begin{center}\renewcommand{\arraystretch}{0.94}\small\setlength{\tabcolsep}{5pt}\begin{tabular}{rrrrrrr}\toprule
$i$&$L$&$H$&attained&holes&first&last\\\midrule
17&29&90&59&3&30&86\\
18&30&99&63&7&31&97\\
19&34&109&66&10&35&108\\
20&40&120&69&12&105&119\\
21&41&121&71&10&42&120\\
22&46&123&75&3&119&121\\
23&51&126&76&0&--&--\\
24&54&132&79&0&--&--\\
25&55&141&82&5&56&139\\
26&60&151&84&8&139&150\\
27&64&162&88&11&149&161\\
28&67&163&90&7&69&162\\
29&69&165&92&5&70&163\\
30&70&171&93&9&71&169\\
31&76&181&92&14&77&180\\
32&87&192&93&13&88&191\\
33&93&193&93&8&94&192\\
\bottomrule\end{tabular}\end{center}
\lead{Reading the support.} Among the two ranges together the largest number of holes is 14, first reached at $i=11$. There are 3467 distinct pairs over the full range of inversion counts.
\clearpage\subsection*{Rankings of length 13 (lower range)}
The other half follows by replacing $(i,d)$ with $(78-i,364-d)$. The final columns give the first and last missing interior costs.
\begin{center}\renewcommand{\arraystretch}{0.94}\small\setlength{\tabcolsep}{5pt}\begin{tabular}{rrrrrrr}\toprule
$i$&$L$&$H$&attained&holes&first&last\\\midrule
0&0&0&1&0&--&--\\
1&1&1&1&0&--&--\\
2&2&3&2&0&--&--\\
3&3&6&4&0&--&--\\
4&4&10&6&1&9&9\\
5&5&15&9&2&13&14\\
6&6&21&13&3&18&20\\
7&8&28&16&5&21&27\\
8&9&36&21&7&27&35\\
9&11&45&26&9&34&44\\
10&13&55&32&11&42&54\\
11&14&66&39&14&46&65\\
12&16&78&46&17&55&77\\
13&19&79&51&10&65&78\\
14&21&81&56&5&74&79\\
15&22&84&60&3&23&79\\
16&25&88&62&2&26&87\\
17&29&93&63&2&91&92\\
18&30&101&69&3&31&100\\
19&34&110&74&3&104&107\\
\bottomrule\end{tabular}\end{center}
The cost spread at the end of this range is $76$.
\clearpage\subsection*{Rankings of length 13 (upper range)}
The other half follows by replacing $(i,d)$ with $(78-i,364-d)$. The final columns give the first and last missing interior costs.
\begin{center}\renewcommand{\arraystretch}{0.94}\small\setlength{\tabcolsep}{5pt}\begin{tabular}{rrrrrrr}\toprule
$i$&$L$&$H$&attained&holes&first&last\\\midrule
20&37&120&79&5&113&118\\
21&39&131&82&11&40&130\\
22&40&143&87&17&41&142\\
23&44&144&90&11&45&143\\
24&49&146&91&7&50&144\\
25&55&149&92&3&56&144\\
26&56&153&94&4&57&152\\
27&62&162&98&3&156&159\\
28&67&172&101&5&165&170\\
29&69&183&105&10&70&182\\
30&70&195&109&17&71&194\\
31&76&196&110&11&77&195\\
32&81&198&112&6&82&196\\
33&85&201&113&4&90&196\\
34&88&211&114&10&90&209\\
35&90&222&115&18&91&221\\
36&91&234&116&28&92&233\\
37&103&235&115&18&104&234\\
38&104&237&115&19&105&235\\
39&116&248&115&18&117&247\\
\bottomrule\end{tabular}\end{center}
\lead{Reading the support.} Among the two ranges together the largest number of holes is 28, first reached at $i=36$. There are 5293 distinct pairs over the full range of inversion counts.
\clearpage\subsection*{Rankings of length 14 (lower range)}
The other half follows by replacing $(i,d)$ with $(91-i,455-d)$. The final columns give the first and last missing interior costs.
\begin{center}\renewcommand{\arraystretch}{0.94}\small\setlength{\tabcolsep}{5pt}\begin{tabular}{rrrrrrr}\toprule
$i$&$L$&$H$&attained&holes&first&last\\\midrule
0&0&0&1&0&--&--\\
1&1&1&1&0&--&--\\
2&2&3&2&0&--&--\\
3&3&6&4&0&--&--\\
4&4&10&6&1&9&9\\
5&5&15&9&2&13&14\\
6&6&21&13&3&18&20\\
7&7&28&17&5&21&27\\
8&9&36&21&7&27&35\\
9&11&45&26&9&34&44\\
10&12&55&33&11&42&54\\
11&14&66&39&14&46&65\\
12&16&78&46&17&55&77\\
13&17&91&54&21&18&90\\
14&20&92&61&12&76&91\\
15&22&94&67&6&86&92\\
16&25&97&70&3&90&93\\
17&27&101&74&1&100&100\\
18&28&106&77&2&29&104\\
19&31&113&82&1&111&111\\
20&35&122&85&3&116&121\\
21&39&132&90&4&125&129\\
22&40&143&96&8&41&141\\
\bottomrule\end{tabular}\end{center}
The cost spread at the end of this range is $103$.
\clearpage\subsection*{Rankings of length 14 (upper range)}
The other half follows by replacing $(i,d)$ with $(91-i,455-d)$. The final columns give the first and last missing interior costs.
\begin{center}\renewcommand{\arraystretch}{0.94}\small\setlength{\tabcolsep}{5pt}\begin{tabular}{rrrrrrr}\toprule
$i$&$L$&$H$&attained&holes&first&last\\\midrule
23&44&155&100&12&139&154\\
24&47&168&106&16&149&167\\
25&49&169&108&13&50&168\\
26&50&171&112&10&51&169\\
27&55&174&116&4&56&170\\
28&59&178&116&4&60&177\\
29&66&185&119&1&184&184\\
30&70&195&122&4&71&192\\
31&71&206&125&11&72&204\\
32&77&218&129&13&79&217\\
33&83&231&133&16&212&230\\
34&88&232&135&10&216&231\\
35&90&234&138&7&91&232\\
36&91&237&143&4&92&233\\
37&97&244&146&2&99&240\\
38&102&255&147&7&103&253\\
39&106&267&151&11&110&266\\
40&109&280&153&19&111&279\\
41&111&281&155&16&112&280\\
42&112&283&157&15&113&281\\
43&119&290&157&15&120&288\\
44&132&302&155&16&133&301\\
45&139&315&157&20&140&314\\
\bottomrule\end{tabular}\end{center}
\lead{Reading the support.} Among the two ranges together the largest number of holes is 21, first reached at $i=13$. There are 8108 distinct pairs over the full range of inversion counts.
\clearpage\subsection*{Rankings of length 15 (lower range)}
The other half follows by replacing $(i,d)$ with $(105-i,560-d)$. The final columns give the first and last missing interior costs.
\begin{center}\renewcommand{\arraystretch}{0.94}\small\setlength{\tabcolsep}{5pt}\begin{tabular}{rrrrrrr}\toprule
$i$&$L$&$H$&attained&holes&first&last\\\midrule
0&0&0&1&0&--&--\\
1&1&1&1&0&--&--\\
2&2&3&2&0&--&--\\
3&3&6&4&0&--&--\\
4&4&10&6&1&9&9\\
5&5&15&9&2&13&14\\
6&6&21&13&3&18&20\\
7&7&28&17&5&21&27\\
8&9&36&21&7&27&35\\
9&10&45&27&9&34&44\\
10&12&55&33&11&42&54\\
11&14&66&39&14&46&65\\
12&15&78&47&17&55&77\\
13&17&91&55&20&65&90\\
14&19&105&64&23&76&104\\
15&20&106&72&15&21&105\\
16&23&108&77&9&24&106\\
17&26&111&82&4&103&107\\
18&28&115&86&2&108&114\\
19&31&120&89&1&119&119\\
20&33&126&90&4&34&125\\
21&34&135&98&4&35&134\\
22&38&145&103&5&39&144\\
23&41&156&109&7&42&153\\
24&45&168&115&9&153&166\\
25&49&181&119&14&163&180\\
\bottomrule\end{tabular}\end{center}
The cost spread at the end of this range is $132$.
\clearpage\subsection*{Rankings of length 15 (upper range)}
The other half follows by replacing $(i,d)$ with $(105-i,560-d)$. The final columns give the first and last missing interior costs.
\begin{center}\renewcommand{\arraystretch}{0.94}\small\setlength{\tabcolsep}{5pt}\begin{tabular}{rrrrrrr}\toprule
$i$&$L$&$H$&attained&holes&first&last\\\midrule
26&50&195&126&20&51&194\\
27&54&196&130&13&178&195\\
28&57&198&134&8&183&196\\
29&59&201&138&5&60&197\\
30&60&205&139&7&61&204\\
31&65&210&141&5&66&209\\
32&73&220&143&5&76&219\\
33&74&231&150&8&75&228\\
34&80&243&153&11&81&241\\
35&87&256&156&14&88&255\\
36&91&270&160&20&92&269\\
37&92&271&164&16&93&270\\
38&99&273&166&9&101&271\\
39&105&276&169&3&269&272\\
40&109&280&170&2&273&279\\
41&111&291&175&6&112&288\\
42&112&303&178&14&113&301\\
43&119&316&183&15&120&315\\
44&125&330&186&20&126&329\\
45&130&331&188&14&131&330\\
46&134&333&189&11&138&331\\
47&137&336&189&11&139&332\\
48&139&348&190&20&140&346\\
49&140&361&191&31&141&360\\
50&154&375&191&31&155&374\\
51&155&376&191&31&156&375\\
52&169&378&190&20&170&376\\
\bottomrule\end{tabular}\end{center}
\lead{Reading the support.} Among the two ranges together the largest number of holes is 31, first reached at $i=49$. There are 11718 distinct pairs over the full range of inversion counts.

\end{document}